\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.87in,vmargin=0.78in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Well-mixing permutations and pairs of Latin squares},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}

\begin{document}
\begin{center}
{\LARGE\bfseries Well-mixing permutations and pairs of Latin squares\par}
\vspace{7pt}
Sarvesh Kapre \quad December 13, 2026
\end{center}

\begin{abstract}
We identify the equivalence relation in Joseph Van Name's counting
question with trisotopy for sets of two mutually orthogonal Latin
squares. This identifies the correct column in a published census.
We give a short derivation and a Lean verification of the equivalence,
and classify the prime-field examples \((x+y,x+ry)\) under arbitrary
permutations of the four alphabets.
\end{abstract}

\section{Four coordinate conditions from two}

Let \(X\) be a finite alphabet of size \(n\). A Latin square is a function
\(X^2\to X\) that is bijective in either variable with the other fixed.
A permutation \(T\) of \(X^2\) is \emph{well-mixing} if the two coordinates
of \(T\) and the two coordinates of \(T^{-1}\) are Latin squares.
Van Name \cite{van} allows independent relabeling of the two input and
two output alphabets, interchanging the two inputs and interchanging
the two outputs.

\begin{theorem}
Well-mixing permutations modulo these operations are in bijection with
trisotopy classes of unordered pairs of orthogonal Latin squares for
\(n\ge2\).
\end{theorem}

\begin{proof}
Write \(T=(A,B)\). Orthogonality says that each ordered pair of symbols
occurs in exactly one cell, precisely the condition that \(T\) be a
bijection. If \(A\) and \(B\) are Latin, specifying one input coordinate
and one output coordinate determines the other input coordinate
uniquely. Thus fixing one output and varying the other gives every
possible value of either input exactly once. This proves both inverse
conditions.

Independent alphabet maps permute the rows, columns and the two sets
of symbols. Interchanging inputs transposes both squares simultaneously,
while interchanging outputs forgets the order of the pair. These are
exactly the operations of trisotopy on sets in \cite{ew}. For \(n\ge2\)
the two squares are necessarily different, since an equal pair misses
all off-diagonal symbol pairs. Both descriptions reconstruct the map up
to the stated operations.
\end{proof}

At orders zero and one there is a single permutation in each case.
Table 6 of Egan and Wanless \cite{ew}, for sets with two squares and
with simultaneous transposition allowed, gives the positive counts below.
The nonexistence at order six is the classical 36 officers result.
At order two, a square forces every mate to repeat a pair on a diagonal.
\[
\begin{array}{c|rrrrrrrr}
 n&2&3&4&5&6&7&8&9\\ \hline
 \text{classes}&0&1&1&2&0&14&11\,887&550\,907\,773
\end{array}
\]

\section{The prime-field slopes}

Let \(p\) be prime. For \(r\in\mathbb F_p\setminus\{0,1\}\) put
\(T_r(x,y)=(x+y,x+ry)\). The determinant is \(r-1\), and the four
coefficients are nonzero. The theorem shows that \(T_r\) is well-mixing.

\begin{theorem}
For admissible slopes \(r,s\), the maps \(T_s\) and \(T_r\) are equivalent
if and only if \(s=r\) or \(sr=1\). For odd \(p\) the family represents
exactly \((p-1)/2\) classes.
\end{theorem}

\begin{proof}
Absorb the two possible interchanges into the rows and columns of the
coefficient matrix of \(T_r\). Write the resulting matrix with rows
\((A,B)\) and \((C,D)\). Equivalence implies the existence of four
permutations \(U,V,P,Q\) of \(\mathbb F_p\) satisfying
\[
 U(x+y)=AP(x)+BQ(y),\qquad V(x+sy)=CP(x)+DQ(y).
\]
After subtracting each function's value at zero, both equations still
hold. Use the same letters for the translated functions. Setting one
argument to zero in the first relation gives \(U(x)=AP(x)\),
\(U(y)=BQ(y)\), and hence \(U(x+y)=U(x)+U(y)\). Since 1 generates
the additive group, \(U(s)=sU(1)\). Thus \(AP(s)=sBQ(1)\).
Taking \((x,y)=(s,0),(0,1)\) in the second relation gives
\(CP(s)=DQ(1)\). Since \(Q(1)\ne0\), we have \(AD=sBC\).

The ratio \(AD/(BC)\) starts at \(r\) and is inverted by either single
interchange. Conversely, interchanging the inputs and multiplying the
second output by \(r^{-1}\) takes \(T_r\) to \(T_{r^{-1}}\). Of the
\(p-2\) slopes when \(p\) is odd, only \(-1\) is fixed by inversion.
The orbit count is \(1+(p-3)/2\).
\end{proof}

In particular the family gives five classes at order eleven. The full
count at that order does not follow. Already at seven the three
slope classes account for only part of the fourteen classes.

\section{Checks and scope}

The \href{https://github.com/sarveshkapre/discoveries/tree/5ae691366a525e9784149cd5d404ad72cecd915e/solves/well-mixing-permutations}{proof package} includes a direct enumeration at
orders two to five. Normalize the first row of each square and the
first column of the first square to the alphabet in order. This can
always be done by permuting rows and symbols. Enumerate the remaining
rows as permutations, rejecting repeated column symbols or repeated
ordered pairs. For each choice of the two swaps, row order and first
column, the first square's first column forces its symbol labels.
Its first row then forces the column order, and the other first row
forces the remaining labels. This visits every normalized representative
of the orbit.

The counts of normalized ordered pairs are \(0,1,2,18\), respectively.
At order four the two representatives are equivalent. At order five
the two classes have 6 and 12 representatives. The program also checks
all inverse conditions. The counts for larger orders in the table come
from the literature.

The Lean files check the coordinate equivalence and the classification
of slopes with independent alphabet permutations. They use the
conventions of the formal question \cite{stmt}, whose numerical target
covers orders zero through three. The census is separate. Sarvesh
Kapre directed the study. OpenAI Codex developed the verification,
wrote code and Lean proofs and drafted this note. No priority is claimed.

\end{document}